\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hmargin=1.10in,vmargin=1in]{geometry}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\oo}{\mathfrak o}
\newcommand{\Gg}{\mathfrak g}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Hom}{Hom}

\title[A counterexample to stability]{A counterexample to a stability question for unramified multiplicity one symmetric pairs}
\author{Rui Chen}

\hypersetup{pdftitle={A counterexample to stability question for unramified multiplicity one symmetric pairs}}


\begin{document}
\begin{abstract}
We construct a split reductive symmetric pair over $\QQ_{17}$ with
multiplicity at most one for every irreducible unramified representation and which is not a stable symmetric pair. 
\end{abstract}
\maketitle

\section{Introduction}

Let $k$ be a $p$-adic local field of characteristic zero with ring of
integers $\oo$. For a symmetric pair $(G,H,\theta)$, fix a hyperspecial
compact subgroup $K\subset G(k)$. An irreducible smooth complex
representation $\pi$ is unramified with respect to $K$ if $\pi^K\ne0$.
We say that the pair has \emph{unramified multiplicity one} if
\[
 \dim\Hom_{G(k)}\bigl(\pi,C^\infty(H(k)\backslash G(k))\bigr)\leq 1
\]
for every such $\pi$. Here $G(k)$ acts by right translation.

Aizenbud and Gourevitch call a symmetric pair satisfying
Definition~\ref{stable} a good pair~\cite[Definition 7.1.6]{ag}.
We use Carmeli's term \emph{stable} for the same property~\cite{carmeli}.
We consider the following question.
\begin{equation}\label{question}
\text{Does unramified multiplicity one imply stability of a symmetric pair?}
\end{equation}

We take
\[
 k=\QQ_{17},\qquad (n_1,\ldots,n_6)=(4,4,8,8,4,8),
 \qquad h_j=n_j/2.
\]
Let $T=\Gm^6$, with coordinates $t=(s_1,t_1,s_2,t_2,u,v)$, and put
\[
 \tau(t)=(t_1,s_1,t_2,s_2,u,v).
\]
Write $p_i:T\to\Gm$ for the $i$-th coordinate projection. Define
$\chi_j=c_j^{h_j}$ using the characters
\begin{align}
 c_1&=p_1p_2p_3p_6, & c_2&=p_3,       \label{eq:c}\\
 c_3&=p_1p_6,       & c_4&=p_1,        \\
 c_5&=p_1p_3p_5p_6, & c_6&=p_1p_3p_5.  \label{eq:c6}
\end{align}

We introduce the group $G$ as
\begin{equation}\label{eq:G}
 G=\left\{((A_j,B_j)_j,t)\in\prod_{j=1}^6\GL_{n_j}^2\times T\ \middle|
 \begin{aligned}
 \det A_j&=\chi_j(t),\\
 \det B_j&=\chi_j(\tau t)\quad(1\leq j\leq6)
 \end{aligned}\right\}.
\end{equation}
The involution
\begin{equation}\label{eq:H}
 \theta((A_j,B_j)_j,t)=((B_j,A_j)_j,\tau t)
\end{equation}
has fixed subgroup $H=G^{\theta}$. 

\begin{theorem}\label{thm:main}
The symmetric pair defined by \eqref{eq:G}--\eqref{eq:H} has unramified multiplicity one
(Proposition~\ref{prop:unramified-multiplicity-one})
and fails stability (Proposition~\ref{unstable}).
\end{theorem}

\section{Unramified multiplicity one}\label{sec:unramified}

Write $S=T^\tau=\{(a,a,b,b,u,v)\}$ and let $p:G\to T$ be the
torus projection. For a unit $x$ in a coefficient ring set
$\delta_n(x)=\diag(x,1,\ldots,1)$. The homomorphism
\[
 \iota(t)=\bigl((\delta_{n_j}(\chi_j(t)),
                    \delta_{n_j}(\chi_j(\tau t)))_j,t\bigr)
\]
splits $p$ over $\ZZ_{17}$ and restricts to a section $S\to H$.
The kernels of $G\to T$ and $H\to S$ are respectively
$\prod_j\SL_{n_j}^2$ and its blockwise diagonal copy
$\prod_j\SL_{n_j}$. These descriptions give smooth group schemes
with connected reductive geometric fibers. Indeed, the semidirect
product descriptions give smoothness and connectedness, and in each
fiber a connected normal unipotent subgroup maps trivially to the
torus and hence lies in the semisimple kernel. The diagonal matrices
give a split maximal torus in each group, since in each matrix factor the
diagonal torus of $\SL_{n_j}$ already has diagonal centralizer.
In particular $G$ is split reductive and $K=G(\ZZ_{17})$ is hyperspecial.

For context we recall the general criterion of Sakellaridis. If $X$
is a homogeneous affine spherical variety for a connected split
reductive group $L$, write $A^*$ for the unramified character torus
of a maximal split torus of $L$, and use $A_X^*$, $\delta_{(X)}$,
$W$, and $W_X$ for the corresponding objects of \cite[\S8]{sake}.
The restriction map in that criterion is
\[
 \CC[A^*]^W\longrightarrow
 \CC[\delta_{(X)}^{1/2}A_X^*]^{W_X}.
\]

\begin{theorem}[{\cite[Corollary 8.0.4]{sake}}]\label{uniform}
Assume the standing hypotheses of \cite[\S\S1.1, 1.7, 8]{sake},
including its integral orbit axioms and the single rational open
Borel orbit hypothesis, and assume Statements 6.3.1 and 7.1.5 of
loc.\ cit.\ for the spherical roots and virtual weighted colors.
If the restriction map is surjective, then every irreducible
unramified representation $\pi$ of $L(k)$ satisfies
\[
 \dim\Hom_{L(k)}\bigl(\pi,C^\infty(X(k))\bigr)\le 1 .
\]
\end{theorem}

\begin{proof}
Let $K_L$ be the hyperspecial subgroup and $\mathcal H$ its spherical
Hecke algebra. By \cite[Corollary 8.0.4(1)]{sake},
$C_c^\infty(X(k))^{K_L}$ is cyclic over $\mathcal H$. Pair it with
$C^\infty(X(k))^{K_L}$ by integration against an invariant measure.
This pairing separates functions, since the compact open $K_L$-orbits
have positive volume. If $f$ is a simultaneous eigenfunction with
character $\omega$, its pairing with $h$ applied to a cyclic generator
is its pairing with the generator multiplied by $\omega(h^\vee)$,
where $h^\vee(g)=h(g^{-1})$. Thus each eigenspace has dimension at
most one. An $L(k)$-equivariant map out of $\pi$ is
determined by the image of a nonzero spherical vector, which spans
$\pi^{K_L}$ and must map into the eigenspace for its Hecke character.
\end{proof}

For the pair \eqref{eq:G}--\eqref{eq:H} we give a direct proof.
It rests on a choice of double-coset representatives for which
averaging a spherical vector determines every $H(k)$-invariant
functional from its value on that vector.

\begin{lemma}\label{lem:compact}
Every double coset in $H(k)\backslash G(k)/K$ has a representative
$g_0$ such that $Kg_0K\subset H(k)g_0K$.
\end{lemma}

\begin{proof}
Put $\varpi=17$ and let $\nu$ be the valuation with $\nu(\varpi)=1$.
For $t=(s_1,t_1,s_2,t_2,u,v)$ the class of $t$ modulo
$S(k)T(\oo)$ is determined by the two integers
$x=\nu(t_1/s_1)$ and $y=\nu(t_2/s_2)$. Indeed, division by an
element of $S(k)$ allows us to set $s_1,s_2,u,v$ equal to $1$,
and $T(\oo)$ removes the remaining unit factors. Thus, using
$\iota(S(k))$ on the left and $\iota(T(\oo))$ on the right, we may
take the torus component to be
\[
 t=(1,\varpi^x,1,\varpi^y,1,\varpi^e),
 \qquad e=\begin{cases}1& x\ \text{odd and }y\ \text{even},\\
                        0&\text{otherwise}.\end{cases}
\]
The last coordinate may be chosen freely because $S$ contains the
last coordinate subtorus.
The valuations of the six characters in \eqref{eq:c}--\eqref{eq:c6} are
\begin{align*}
 (\nu c_j(t))_j      &=(x+e,0,e,0,e,0),\\
 (\nu c_j(\tau t))_j &=(x+y+e,y,x+e,x,x+y+e,x+y).
\end{align*}
In each column at least one entry is even. For $x$ even this holds
throughout the first row. For $x,y$ both odd only its first entry
is odd, and $x+y$ is even. In the remaining case $e=1$, the only odd
entries of the first row are in columns $3$ and $5$, where the second
row has even entries.

Write the matrix components as $(A_j,B_j)$. Since $t$ has pure
uniformizer powers as coordinates and $\chi_j=c_j^{n_j/2}$, at least
one matrix in each pair has determinant $\lambda_j^{n_j}$ for some
$\lambda_j\in k^\times$. If that matrix is $M_j$, multiplication on
the left by $\lambda_j M_j^{-1}$ on both blocks is allowed in the
diagonal $\SL_{n_j}(k)$ and makes $M_j$ scalar. We can also make the
other block diagonal. Indeed, elementary divisors over $\oo$ give
$P,Q\in\GL_{n_j}(\oo)$ with $PMQ$ diagonal for the other block $M$.
Multiplying $P$ on the left and $Q$ on the right by diagonal unit
matrices makes both determinants one and preserves diagonality.
Apply $P$ on the left of both blocks, then $P^{-1}$ on the right of
the scalar block and $Q$ on the right of the other. These operations
belong to $H(k)$ and $K$, respectively. Denote the resulting
representative by $g_0$.

The subgroup $\iota(T(\oo))$ commutes with $g_0$, since all the
matrices are diagonal. As
$K=(\prod_j\SL_{n_j}(\oo)^2)\iota(T(\oo))$, it remains to move a
pair $(U,V)\in\SL_{n_j}(\oo)^2$ past the $j$th block $(A,B)$.
If $A$ is scalar, then
\[
 (UA,VB)=(V,V)(A,B)(V^{-1}U,I).
\]
If $B$ is scalar, then
\[
 (UA,VB)=(U,U)(A,B)(I,U^{-1}V).
\]
In each identity the left factor belongs to the diagonal subgroup
and the right factor is integral of determinant one. Taking the
product over $j$ proves the inclusion.
\end{proof}

\begin{proposition}\label{prop:unramified-multiplicity-one}
The symmetric pair $(G,H)$ defined by \eqref{eq:G}--\eqref{eq:H}
has unramified multiplicity one with respect to $K=G(\ZZ_{17})$.
\end{proposition}

\begin{proof}
Let $\pi$ be irreducible and $K$-spherical. By the spherical
representation theorem, $\pi^K=\CC w$ for any nonzero spherical
vector $w$ \cite[\S6]{gross}. Fix $\ell\in\Hom_{H(k)}(\pi,\CC)$.
For $g_0$ as in Lemma~\ref{lem:compact}, the function
$g\mapsto\ell(\pi(g)w)$ is constant on $Kg_0K$, since it is
left $H(k)$-invariant and right $K$-invariant. Give $K$ volume one.
Then
\[
 \ell(\pi(g_0)w)
 =\ell\!\left(\int_K\pi(k'g_0)w\,dk'\right)
 =a_{g_0}\ell(w),
\]
where the averaged vector lies in $\pi^K$ and equals $a_{g_0}w$.
The integral is a finite sum after passage to a sufficiently small
open subgroup of $K$. If $\ell(w)=0$, the matrix coefficient therefore
vanishes on every $H(k)g_0K$. The $G(k)$-translates of $w$ span
$\pi$, so $\ell=0$. Evaluation at $w$ thus embeds
$\Hom_{H(k)}(\pi,\CC)$ in $\CC$. Finally, evaluation of a
$G(k)$-map at the identity coset identifies the Hom space in the
introduction with $\Hom_{H(k)}(\pi,\CC)$. The inverse sends $\ell$
to $v\mapsto[H(k)g\mapsto\ell(\pi(g)v)]$.
\end{proof}

\subsection{Verification of Sakellaridis's criterion}

\begin{proposition}\label{prop:sak-hypotheses}
For $k=\QQ_{17}$ and the integral model of $X=H\backslash G$ over $\oo=\ZZ_{17}$,
all the hypotheses of Theorem~\ref{uniform} hold. In particular
$\delta_{(X)}=1$, and the restriction
\[
              \CC[A^*]^W\longrightarrow\CC[A_X^*]^{W_X}
\]
is surjective. Consequently Theorem~\ref{uniform} also gives
Proposition~\ref{prop:unramified-multiplicity-one}.
\end{proposition}

\begin{proof}
\emph{The open orbit and its integral model.}
Take the Borel $B$ lower triangular in the first matrix of each pair
and upper triangular in the second. Write $A$ for its diagonal torus.
Identify $Q=T/S$ with $\Gm^2$ by $z(t)=(t_1/s_1,t_2/s_2)$.
Define six characters of $Q$ by
\[
 (\eta_j(z))_j=(z_2,z_2,z_1,z_1,z_1z_2,z_1z_2).
\]
Indeed, $c_j(\tau t)/c_j(t)=\eta_j(z(t))$. Over $\oo$ the map
$g\mapsto((A_j^{-1}B_j)_j,z(t))$ identifies $X$ with
\begin{equation}\label{eq:integral-X}
 \left\{((Y_j)_j,z)\in\prod_j\GL_{n_j}\times Q
          \ \middle|\ \det Y_j=\eta_j(z)^{h_j}\right\}.
\end{equation}
To see this over any $\oo$-algebra, lift $z$ to $t=(1,z_1,1,z_2,1,1)$,
set $A_j=\delta_{n_j}(\chi_j(t))$, and take $B_j=A_jY_j$.
This gives a section, and two lifts differ by a unique left multiplier
in $H$. In particular $X(k)=H(k)\backslash G(k)$. The model is smooth
and affine, since multiplying $Y_j$ on the left by
$\delta_{n_j}(\eta_j(z)^{-h_j})$ identifies it as a scheme with
$Q\times\prod_j\SL_{n_j}$. The derived group of $G$ is
$\prod_j\SL_{n_j}^2$ and is simply connected.

The open orbit through $x_0=H$ is given by nonvanishing of all proper
leading principal minors of the $Y_j$. Gaussian elimination factors
each matrix there as lower unitriangular, diagonal, and upper
unitriangular. The diagonal locus is $A_X=A/(A\cap H)$: the section
just constructed takes diagonal tuples to $A$. Thus the open orbit is
a product of $A_X$ with the two families of unitriangular groups over
$\oo$. It is smooth, has homogeneous special fiber, and its $k$-points
are one $B(k)$-orbit. The group $G$ and the stabilizer $H$ are
unimodular, so $X(k)$ has an invariant measure. The open stabilizer
$B\cap H=A\cap H$ is a split torus, and $\delta_B$ is trivial on it
because the two triangular factors have opposite roots. This gives a
$B(k)$-invariant measure on the open orbit. Every simple minimal
parabolic enlarges that orbit, so $P(X)=B$, its Levi is $A$, and
$\delta_{(X)}=1$.

\emph{Bruhat strata and Axiom 2.2.1.}
In \eqref{eq:integral-X} the $B$-strata are indexed by tuples
$w=(w_j)\in\prod_j\mathfrak S_{n_j}$: the $j$th matrix lies in
$B^-_{n_j}\dot w_j B^+_{n_j}$. Here $B^\pm_n$ are the triangular
Borels of $\GL_n$, and we take signed permutation representatives of
determinant one. The torus $Q$ is free to vary. Indeed, the diagonal
factor used to trivialize \eqref{eq:integral-X} preserves these cells,
the section $\iota$ moves between fibers, and the determinant-one
triangular groups act transitively on each cell with fixed determinant.
The integral cells are products of split tori and affine spaces by
Bruhat elimination. Their frontiers are the usual unions of Bruhat
cells, defined by the same northwest submatrix rank conditions over
$\oo$ and in both fibers. In particular the boundaries, also for a
union of two cells related by a minimal parabolic, acquire no extra
special-fiber stratum: every boundary cell is flat over $\oo$ and
its generic fiber is dense in it.

To identify the rank-one quotient, take the representative
$((\dot w_j)_j,1)$ of a stratum $Y$ and enlarge one triangular factor
to $P_\alpha$. The stabilizer projected to
$P_\alpha/\operatorname{rad}(P_\alpha)\simeq\mathrm{PGL}_2$ preserves
one coordinate line: the other flag in the same block is a full
coordinate flag in permutation order, and it singles out one of the
two lines in the affected two-dimensional flag quotient. The image
is its entire Borel. It contains the corresponding elementary
unipotent matrices, acting on both flags with the permutation
conjugacy, and the diagonal $\SL_2$-torus maps onto the adjoint
torus as a group scheme for the faithfully flat topology. These
matrix descriptions work over $\oo$. Thus $YP_\alpha/
\operatorname{rad}(P_\alpha)$ is a split Borel quotient of
$\mathrm{PGL}_2$, of type U in \cite[\S2.2]{sake}.
Together with the boundary description this gives Axiom 2.2.1 and
excludes all type-N edges.

\emph{The Cartan and Iwahori axioms.}
Let $\Lambda=X_*(A)$ and $\Lambda_X=X_*(A_X)$. Write $\ell_j(\xi)=\langle c_j,\xi\rangle$ for $\xi\in X_*(T)$.
An element of $\Lambda$ consists of an exponent vector $\xi$ and
two integer vectors $a_j,b_j$ of length $n_j$ in each block with
\[
 \sum_i a_{ji}=h_j\ell_j(\xi),\qquad
 \sum_i b_{ji}=h_j\ell_j(\tau\xi).
\]
An element of $\Lambda_X$ consists of $q\in X_*(Q)$ and integer
vectors $m_j$ with $\sum_i m_{ji}=h_j\langle\eta_j,q\rangle$.
The projection of lattices is
\begin{equation}\label{eq:lattice-restriction}
 \operatorname{pr}_X(a,b,\xi)=((b_j-a_j)_j,z_*(\xi)),
\end{equation}
where $z_*(\xi)$ denotes the image of $\xi$ in $X_*(Q)$.
The antidominant cone consists of the $m_{j1}\le\cdots\le m_{jn_j}$
in each block. Indeed for a symmetric variety it is the image of the
ambient antidominant cone over $\QQ$ \cite[\S2.1]{sake}. Here $a_j$
is decreasing and $b_j$ increasing in that cone. Conversely any
increasing $m_j$ lifts rationally by taking $a_j$ constant with its
prescribed sum and $b_j=a_j+m_j$.

The invariants of a $K$-orbit are the two valuations of $z$ and the
ordered elementary-divisor exponents of every $Y_j$. They determine
the orbit. First normalize $z$ to pure powers of $17$ using
$\iota(T(\oo))$. Smith normal form in block $j$ gives integral
invertible $P,R$ with $PY_jR=D_j=\diag(17^{m_{ji}})_i$.
At the normalized $z$ the determinants of $Y_j$ and $D_j$ agree.
Thus $\det P\det R=1$, and replacing $(P,R)$ by $(EP,RE^{-1})$
for a diagonal unit matrix $E$ makes both determinants one while
fixing $D_j$. These left and right operations on $Y_j$ are induced
by the two $\SL_{n_j}(\oo)$ factors of $K$. Conversely the invariants
are unchanged under $K$. Hence $X(k)/K$ is precisely the set of
antidominant integral parameters just described (Axiom 2.4.1).

For Axiom 2.4.2 take any diagonal point in $A_X^+$, with block
$D=\diag(d_1,\ldots,d_n)$, so that $\nu(d_i)\le\nu(d_{i+1})$.
For an element of the Iwahori $J$ write $(C,E)$ for its blocks.
They are respectively lower and upper triangular modulo $17$. Gaussian
elimination over $\oo$ gives $C^{-1}=L U$ with $L$ integral lower
triangular invertible and $U$ upper unitriangular congruent to $I$
modulo $17$. Then $(D^{-1}UD)E$ is integral and upper triangular
modulo $17$, so it has a factorization $L'R$ with $L'$ lower
unitriangular and $R$ upper triangular integral invertible. Now
\[
       C^{-1}DE=L(DL'D^{-1})\,D\,R .
\]
The left factor is integral lower triangular invertible by the order
of the valuations. Its determinant is $(\det C)^{-1}$, and
$\det R=\det E$. Taking its inverse as the first block, $R$ as the
second block, and the original torus component in $T(\oo)$ produces
an element of $B(\oo)$ with exactly the same action on the given
point. Thus $xJ\subset xB(\oo)$ for every $x\in A_X^+$.

\emph{Spherical roots and virtual weighted colors.}
On the Bruhat indices the ambient Weyl group acts separately by left
and right permutations, since each simple step exchanges adjacent
positions or adjacent values. The open index is the identity tuple.
Its stabilizer is the blockwise diagonal
$W_X=\prod_j\mathfrak S_{n_j}$, using $P(X)=B$ and
\cite[\S2.2]{sake}. The simple reflection for positions $i,i+1$ in
block $j$ is the product of the corresponding left and right simple
reflections. Their length-two path passes through the same
codimension-one cell reached from the open orbit on either side.
Thus the normalized spherical root is the sum of the two corresponding
simple roots, of type G in the notation of \cite[\S6.2]{sake}.
Its supporting Levi has derived group $\SL_2\times\SL_2$.
Thus \cite[Theorem 6.3.2]{sake} applies. In this case the
rank-one computation is exactly the two-sided group computation in
\cite[Example 5.4.1]{sake}: the adjacent root subgroups act by left
and right multiplication on the same two-dimensional matrix block.
This verifies Statement 6.3.1.

For clarity, the color in this path is the divisor of the leading
$i$-rowed principal minor $\Delta_{ji}$ in block $j$. Its valuation
on $A_X$ is the cocharacter
$\beta_{ji}=e_{ji}-e_{j,i+1}$, with zero torus component, where
$e_{ji}$ denotes a standard coordinate vector in the $j$th block.
Indeed the other leading minors and the $Q$-coordinates are units
at its generic point, and $\Delta_{ji}$ vanishes there to order one.
For the order of vanishing, take $z=(1,1)$ and the identity matrices
with one two-by-two block replaced by
$\left(\begin{smallmatrix}s&-1\\1&0\end{smallmatrix}\right)$ at
positions $i,i+1$, where $\Delta_{ji}=s$ and all the other leading
minors equal one. On the diagonal locus successive quotients of the
leading minors are the diagonal coordinates. These evaluations give
$\beta_{ji}$, and the Bruhat cells of codimension one exhaust the
colors. Each color is defined over $k$, belongs to its single type-G root and
has weight $\langle\beta_{ji},\rho_{P(X)}\rangle=1$, as seen by
lifting $\beta_{ji}$ to the right simple coroot. The definition in
\cite[\S7.1]{sake} therefore gives, with multiplicity one,
\[
 \Theta=\{(e_{ji}-e_{jl},+,1):1\le j\le6,\ 1\le i,l\le n_j,\ i\ne l\}.
\]
The cone of color valuations is generated by the adjacent differences
$\beta_{ji}$, so the positive members have $i<l$. Each simple
transposition sends exactly its own positive simple coroot to a
negative one. This proves both assertions of Statement 7.1.5.

\emph{Surjectivity on invariants.}
The coordinate rings of $A^*$ and $A_X^*$ are the group algebras
$\CC[\Lambda]$ and $\CC[\Lambda_X]$. Restriction sends $e^\lambda$
to $e^{\operatorname{pr}_X(\lambda)}$ by \eqref{eq:lattice-restriction}. Fix
$\mu=((m_j)_j,(x,y))\in\Lambda_X$. Lift $(x,y)$ to
$\xi=(0,x,0,y,0,e)$ with $e$ chosen as in Lemma~\ref{lem:compact}.
The two valuation rows in its proof say, for each $j$, that either
$\ell_j(\xi)$ or $\ell_j(\tau\xi)$ is even. In the first case
choose the constant vector $a_j=(\ell_j(\xi)/2) (1,\ldots,1)$ and put
$b_j=a_j+m_j$. In the other case choose
$b_j=(\ell_j(\tau\xi)/2) (1,\ldots,1)$ and put $a_j=b_j-m_j$.
In each case the constant vector has length $n_j$. Since $n_j=2h_j$ and the sum of
$m_j$ is prescribed, both determinant equations hold. These choices
give a lift $\lambda\in\Lambda$ of $\mu$ with a constant vector on
at least one side of every block.

The two symmetric groups of each ambient block permute $a_j,b_j$
independently, whereas $W_X$ permutes the entries of $m_j$.
With one vector constant, subtraction gives a bijection of the
\emph{distinct} ambient and relative orbit points in that block,
including when entries repeat. The Weyl groups fix the torus
coordinates. Taking products yields
\[
 \left.\sum_{\lambda'\in W\lambda}e^{\lambda'}\right|_{A_X^*}
       =\sum_{\mu'\in W_X\mu}e^{\mu'} .
\]
The sums on the right form a basis of $\CC[\Lambda_X]^{W_X}$.
This proves surjectivity and completes the verification of the
hypotheses, independently of the multiplicity conclusion.
\end{proof}

\section{Stable symmetric pairs}

\subsection{Symmetric pairs}

\begin{definition}
A \textbf{symmetric pair} is a triple $(G,H,\theta)$, where $G$ and
$H\subset G$ are reductive groups, $\theta$ is an involution of $G$,
and $H=G^\theta$. We call the pair \textbf{connected} if $H\backslash G$
is connected as an algebraic variety.
\end{definition}

For a symmetric pair $(G,H,\theta)$, define the anti-involution
$\sigma(g)=\theta(g^{-1})$ and the symmetrization map
\[
 s:G\longrightarrow G^\sigma,\qquad s(g)=g\sigma(g).
\]
For $\Gg=\operatorname{Lie}(G)$, we write
$\Gg^\sigma=\ker(d\theta+1)$, since $d\sigma=-d\theta$. The adjoint action of $H$ preserves this space.

\begin{definition}\label{stable}
The pair $(G,H,\theta)$ is \emph{stable} if $\sigma(H(k)gH(k))=H(k)gH(k)$
for every $g\in G(k)$ whose double coset is closed in the $k$-adic topology. 
\end{definition}

\subsection{An unstable symmetric pair}

In this section, we let 
\[
k=\mathbb{Q}_{17},
\qquad
(n_1,\ldots,n_6)=(4,4,8,8,4,8),
\qquad
(d_1,\ldots,d_6)=(3,3,17,17,51,51).
\]
Choose roots of unity \(i,\zeta\in k\) characterized by
\[
i^2=-1,\qquad i\equiv 4\pmod{17},
\]
and
\[
\zeta^4=-1,\qquad \zeta\equiv 2\pmod{17}.
\]
These roots exist uniquely by Hensel's lemma, and \(\zeta^2=i\).
Write
\[
\zeta_4=i,\qquad \zeta_8=\zeta.
\]

For \(N\in\{4,8\}\) and \(d\in\{3,17,51\}\), let
\[
R(N,d)=
\begin{pmatrix}
0&0&\cdots&0&d\\
1&0&\cdots&0&0\\
0&1&\cdots&0&0\\
\vdots&&\ddots&&\vdots\\
0&0&\cdots&1&0
\end{pmatrix}.
\]
In the basis $1,\rho,\ldots,\rho^{N-1}$ of $k[X]/(X^N-d)$, with
$\rho$ the class of $X$, this is multiplication by $\rho$. Its
characteristic polynomial is $X^N-d$, and $R(N,d)^N=dI_N$. 

Define
\[
Z(N,d)=R(N,d)^{N/2}
\bigl(I_N+R(N,d)\bigr)
\bigl(I_N+\zeta_N R(N,d)\bigr)^{-1}.
\]
Writing $R=R(N,d)$, its characteristic polynomial gives
$\det R=-d$ and $\det(I_N+aR)=1-a^N d$. In particular both
$\det(I_N+R)$ and $\det(I_N+\zeta_N R)$ equal $1-d\ne 0$. Thus
$Z(N,d)$ is defined over $k$ and
\begin{equation}\label{eq:detZ}
 \det Z(N,d)=(-d)^{N/2}=d^{N/2}.
\end{equation}
The six matrices used in the construction are

\[
\begin{aligned}
 Z_1=Z_2&=Z(4,3),  & Z_3=Z_4&=Z(8,17),\\
 Z_5    &=Z(4,51), & Z_6    &=Z(8,51).
\end{aligned}
\]

We set
\[
 A_1=\diag(17^2,1,1,1),\qquad
 A_j=I_{n_j}\ (j=2,\ldots,6),\qquad B_j=A_jZ_j,
\]
and put
\[
 t_*=(1,17,1,3,1,1),\qquad
 g_*=\bigl((A_j,B_j)_{j=1}^6,t_*\bigr).
\]
Writing $\chi(t)=(\chi_j(t))_{j=1}^6$ as defined in the introduction, we obtain
\[
 \begin{aligned}
 (\det A_j)_j&=(17^2,1,1,1,1,1)=\chi(t_*),\\
 (\det B_j)_j&=(51^2,3^2,17^4,17^4,51^2,51^4)=\chi(\tau t_*),
 \end{aligned}
\]
by \eqref{eq:detZ} and the characters
\eqref{eq:c}--\eqref{eq:c6}. Thus $g_*\in G(\QQ_{17})$.

For the remainder of this section $E_j=k(\rho_j)$, where
$\rho_j^{n_j}=d_j$. We first determine the centralizers that enter
the double-coset calculation.

\begin{lemma}\label{lem:centralizer}
Each $E_j/k$ is cyclic of degree $n_j$. For $d_j=3$ it is
unramified, and for $d_j=17,51$ it is totally ramified.
The matrix $Z_j$ has irreducible characteristic polynomial of
degree $n_j$. Its centralizer in $\GL_{n_j}(k)$ is $E_j^\times$
acting by multiplication, and the determinants of its elements form
$\Nm_{E_j/k}(E_j^\times)$.
\end{lemma}

\begin{proof}
Write $(N,d)=(n_j,d_j)$, $\rho=\rho_j$, and $E=E_j$.
For $(N,d)=(4,3)$, a root $\alpha$ of $X^4-3$ over $\FF_{17}$
satisfies $\alpha^{17}=3^4\alpha=13\alpha$.
The element $13$ has order four in $\FF_{17}^\times$, so the four
roots form one Frobenius orbit. The polynomial has irreducible
separable reduction, giving an unramified extension of degree four.
For $d=17$ or $51$ the polynomial $X^N-d$ is Eisenstein at $17$,
so $E/k$ is totally ramified of degree $N$ and $\rho$ is a
uniformizer. Since $\zeta_N\in k$ has order $N$, in all cases the
extension is cyclic with generator $\rho\mapsto\zeta_N\rho$.

In the power basis of $E$, the matrix $Z(N,d)$ represents
multiplication by
\[
 z=\rho^{N/2}\frac{1+\rho}{1+\zeta_N\rho}.
\]
The unique involution of $\operatorname{Gal}(E/k)$ sends $\rho$ to
$-\rho$. It fixes $\rho^{N/2}$ because $N/2$ is even. If it fixed $z$,
cross-multiplication would give $2(1-\zeta_N)\rho=0$, which is
impossible. Every nontrivial subgroup of this cyclic $2$-group
contains the involution, so the stabilizer of $z$ is trivial and
$k[z]=E$. Multiplication by $z$ therefore has irreducible minimal
and characteristic polynomials of degree $N$. A $k$-linear map
commuting with it is $E$-linear on the one-dimensional $E$-space
$E$, hence multiplication by an element of $E$. The determinant
of multiplication by any such element is its field norm.
\end{proof}

\begin{lemma}\label{lem:closed}
The rational double coset $H(k)g_*H(k)$ is closed in $G(k)$.
\end{lemma}

\begin{proof}
For $g=((A_j,B_j)_j,t)$ put $Y_j(g)=A_j^{-1}B_j$. Under left
multiplication by $H(k)$ the matrices $Y_j$ are unchanged. A right
multiplier with blocks $(D_j,D_j)$ sends $Y_j$ to $D_j^{-1}Y_jD_j$.
Let $F$ consist of the $g$ with $t\in t_*S(k)$ such that each $Y_j(g)$
has the characteristic polynomial of $Z_j$. These conditions are
closed in the $k$-adic topology and invariant under both copies of
$H(k)$. Hence $F$ is a closed union of double cosets containing $g_*$.

We show that each double coset in $F$ is relatively open.
Fix $g^0=((A_j^0,B_j^0)_j,t^0)\in F$ and put $Y_j^0=Y_j(g^0)$.
By Lemma~\ref{lem:centralizer} its characteristic polynomial is
irreducible, so any nonzero vector $w_j$ is cyclic. For $Y$ near
$Y_j^0$ the matrix
\[
 P_j(Y)=[\,w_j,\;Yw_j,\;\ldots,\;Y^{n_j-1}w_j\,]
\]
is invertible. In these cyclic bases $Y=Y_j(g)$ and $Y_j^0$ have
the same companion matrix whenever $g\in F$. Consequently
$D_j=P_j(Y_j^0)P_j(Y)^{-1}$ satisfies $D_j^{-1}Y_j^0D_j=Y$ and
tends to the identity as $g\to g^0$. For $g$ sufficiently close to
$g^0$, Hensel's lemma gives an $n_j$th root of $(\det D_j)^{-1}$
in $k$, since $17\nmid n_j$. Multiplying $D_j$ by this scalar
preserves the conjugacy and gives $\det D_j=1$ in every block.

Right multiplication of $g^0$ by $((D_j,D_j)_j,1)\in H(k)$ now
gives the required relative matrices $Y_j(g)$. For the left multiplier
take torus component $t/t^0\in S(k)$ and common blocks
$C_j=A_j(A_j^0D_j)^{-1}$. Their determinants are $\chi_j(t/t^0)$,
so the multiplier belongs to $H(k)$. This gives $g$ itself, because
$B_j=A_jY_j(g)$. All double cosets in $F$ are thus relatively open.
Their complements in $F$ are unions of relatively open double cosets,
so each is also relatively closed. Since $F$ is closed in $G(k)$,
the assertion follows.
\end{proof}

It remains to decide whether the anti-involution preserves this closed
orbit. To record the necessary norm conditions, let
$m(x)=\nu(x)\bmod 2$ and let $\epsilon(x)\in\FF_2$ record the square
class of the residue of the unit $17^{-\nu(x)}x$, with $0$ for a
square and $1$ for a nonsquare. Both are homomorphisms from
$k^\times$ to the additive group $\FF_2$.

\begin{lemma}\label{lem:norms}
Suppose $x^{N/2}$ is a norm from $E=k(\sqrt[N]{d})$ for one of the
pairs $(N,d)$ occurring in the construction. Then
\[
 \begin{array}{c|c}
 d & \text{necessary condition on }x\\ \hline
 3   & m(x)=0\\
 17  & \epsilon(x)=0\\
 51  & \epsilon(x)+m(x)=0 .
 \end{array}
\]
\end{lemma}

\begin{proof}
If $d=3$ then $N=4$ and the extension is unramified. The valuation
of a norm is divisible by four, since all four conjugates have the
same integral valuation. Thus $4\mid 2\nu(x)$.

In the ramified cases put $h=N/2$, $d=17D$, $r=\nu(x)$, and
$x=17^r w$ with $w\in\oo^\times$. Every element of $E^\times$ is
$\rho^l b$ for a unit $b$ of $E$, where $\rho^N=d$ and
$\Nm_{E/k}(\rho)=-17D$. If $\Nm_{E/k}(\rho^l b)=x^h$,
valuation gives $l=hr$. Total ramification means all conjugates
of $b$ have the same residue in $\FF_{17}^\times$, whence
\[
 \bigl(\overline{w}\,(-\overline D)^{-r}\bigr)^h
   =\overline{\Nm_{E/k}(b)}=\overline b^{\,N}.
\]
In the cyclic group $\FF_{17}^\times$ of order $16$, with
$N=2h$ dividing $16$, an $h$th power $a^h$ is an $N$th power
only if $a$ is a square. Indeed, writing $a$ as the $q$th power of a
generator gives $hq\equiv 2hs\pmod{16}$ for some $s$, so $q$ is
even. Finally $-1$ is a square modulo $17$ and $3$ is a nonsquare
($3^8\equiv-1$). For $D=1$ this gives $\epsilon(x)=0$, and for
$D=3$ it gives $\epsilon(x)+m(x)=0$.
\end{proof}

\begin{proposition}\label{unstable}
The symmetric pair defined by \eqref{eq:G}--\eqref{eq:H} is not stable.
\end{proposition}

\begin{proof}[Proof using Carmeli's second obstruction]
Put $r=s(g_*)$ and $P_j=B_jA_j^{-1}=A_jZ_jA_j^{-1}$. In our coordinates,
\[
       r=\bigl((P_j^{-1},P_j)_j,\ t_*/\tau(t_*)\bigr).
\]
By Lemma~\ref{lem:centralizer}, $Z_j$ has separable characteristic
polynomial, so the matrix components of $r$ are semisimple. Its torus
component is semisimple as well. Hence $r$ is a semisimple element of
$s(G(k))$, and the double coset of $g_*$ is closed by
Lemma~\ref{lem:closed}.

Let $C=Z_G(r)(k)$. Since $\theta(r)=r^{-1}$, the involution $\theta$
preserves $C$ and $r$ represents a cocycle for its action on $C$.
Carmeli identifies the second obstruction with the class represented
by $r$ and proves that $r$ is stable exactly when this class is
neutral in $H^1(\theta,C)$ \cite[Propositions 4.18--4.19]{carmeli}.
Here neutrality means that
\begin{equation}\label{eq:central-coboundary}
                     r=c\,\theta(c)^{-1}\qquad\text{for some }c\in C .
\end{equation}
Indeed, in the convention $y^{-1}\theta(y)$ one takes $y=c^{-1}$.
In $G(k)$ the equation already has the solution $g_*$.

We determine when it has a solution in $C$. Set
$F_j=A_j k[Z_j]A_j^{-1}\simeq E_j$ and
$\mathcal N_j=\Nm_{E_j/k}(E_j^\times)$. The two blocks $P_j^{-1}$ and
$P_j$ have the same centralizer $F_j^\times$ in $\GL_{n_j}(k)$, and
the determinant on $F_j^\times$ is the field norm
(Lemma~\ref{lem:centralizer}). Thus an element $c=((U_j,V_j)_j,w)$
of $C$ has $U_j,V_j\in F_j^\times$, with
$\det U_j=\chi_j(w)$ and $\det V_j=\chi_j(\tau w)$.

The torus component of \eqref{eq:central-coboundary} requires
$w/\tau(w)=t_*/\tau(t_*)$, or equivalently $w=t_*s$ with $s\in S(k)$.
The first matrix components require $U_jV_j^{-1}=P_j^{-1}$, hence
$V_j=P_jU_j$. It follows that \eqref{eq:central-coboundary} is
solvable exactly when there exists a \emph{single} $s\in S(k)$ such that
\begin{equation}\label{eq:normreq}
                         \chi_j(t_*s)\in\mathcal N_j
                         \qquad (1\le j\le6).
\end{equation}
For sufficiency, choose $U_j\in F_j^\times$ with that determinant and
set $V_j=P_jU_j$. Since $\det P_j=\chi_j(\tau t_*)/\chi_j(t_*)$
and $\tau(s)=s$, we get $\det V_j=\chi_j(\tau w)$. Also
$V_jU_j^{-1}=P_j$, so these choices solve the full equation in $C$.

Write $s=(a,a,b,b,u,v)$. The six bases of the powers
$\chi_j(t_*s)=c_j(t_*s)^{n_j/2}$ in \eqref{eq:normreq} are
\[
                         (17a^2bv,\ b,\ av,\ a,\ abuv,\ abu).
\]
Apply Lemma~\ref{lem:norms} in each pair of blocks. For $j=1,2$ the
quotient of the bases gives $m(17a^2v)=0$, so $m(v)=1$. For $j=3,4$
the quotient gives $\epsilon(v)=0$. For $j=5,6$ it gives
$\epsilon(v)+m(v)=0$. These three equalities contradict one another
in $\FF_2$. Hence \eqref{eq:normreq} has no solution and
$[r]\ne1$ in $H^1(\theta,C)$. By Carmeli's Proposition~4.19 the
semisimple symmetrization $r$ is unstable. Thus the closed double
coset of $g_*$ is moved by $\sigma$, proving the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:unramified-multiplicity-one} gives the
multiplicity bound for every irreducible $K$-unramified representation
of $G(k)$. Proposition~\ref{unstable} exhibits a closed rational double
coset for this same pair that is moved by $\sigma$. Together they give
a negative answer to \eqref{question}.
\end{proof}

\end{document}